\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{15 December 2026}
\begin{document}
\title[Minimum hulls for $k=6h+1$]{Sheared rows and the minimum hull area\\ of regular polygon animals with $6h+1$ sides}
\newcommand{\area}{\operatorname{area}}
\begin{abstract}
We determine the first correction to the triangular packing
term for whole-side connected arrangements of regular
$k$-gons when $k$ tends to infinity through integers
congruent to one modulo six. At apothem one half the least
hull area of $n$ cells is
$\sqrt3\,n/2+\pi n/(4k)+O(\sqrt n+n/k^2)$, even for paths
with no additional contacts. In the lower bound we divide
a distance excess between the two ends of each edge and
transfer part of it at a pair of contacts making nearly
$120^\circ$. The upper bound uses nearly straight rows
whose stagger differs from a half step to first order.
\end{abstract}
\maketitle

\section{Introduction}
Consider $n$ regular $k$-gons of apothem $1/2$ with
disjoint interiors and connected through whole sides.
Let $H_k(n)$ be the least area of the convex hull of their
union. For $H_k^p(n)$ require a path, with no intersection
between any two nonconsecutive cells. See the authors of the enumeration study
\cite{KK} for polygon animals and \cite[II.10 and II.11(6)]{K}
for the extremal question. We use
\[
                   D=\sqrt3/2,\qquad t=\pi/k.
\]

\begin{theorem}\label{main}
For $k=6h+1$ tending to infinity, uniformly for $n\ge1$,
there is an absolute constant $C$ such that
\[
 n(D+t/4)-C(1+nt^2)\le H_k(n)\le H_k^p(n)
                      \le n(D+t/4)+C(\sqrt n+nt^2).
\]
\end{theorem}

Together with \cite{S,F} this identifies the first nonzero
correction in all odd residues in the range where it
dominates the boundary error. More precisely, for either
minimum $H$, if $k\to\infty$ in a row of the table, then
$H/n=D+c/k^a+o(k^{-a})$ under the condition shown.
\[
\begin{array}{cccl}
\toprule
 k\bmod6 & a & c & \text{condition}\\ \midrule
 1 & 1 & \pi/4 & n/k^2\to\infty\\
 3 & 2 & D\pi^2 & n/k^4\to\infty\\
 5 & 1 & \pi/6 & n/k^2\to\infty\\
\bottomrule
\end{array}
\]
 To express an area in
cell units divide by $(k/4)\tan t$.

The sign of the angular error for $k=6h+1$ is the reverse
of that in \cite{F}. The relevant distances are now on
the rays inside a sector of the tree. Giving each end
of an edge half its weight almost suffices. A narrow
sector may need more, and the issue is whether the other
end can spare it. We show that acyclicity and the grid
of allowed angles together guarantee the transfer.

\section{Distance excess and tree angles}
We recall the local estimates used in \cite{S,F}.
Let $n\ge2$ and choose a spanning tree of the whole-side
contacts. The centres have unit separation, the tree edges
have length one, and the maximum tree degree is six.
At each centre $z$ cut its Voronoi cell by the disk of
radius $1/\sqrt3$ centred at $z$. Write the area of this
intersection as $D+\delta_z$. By \cite[Lemma 2]{S},
$\delta_z\ge0$ and, with at most a bounded number of
exceptions, at least $D+\min(\delta_z,c_0)$ of this area
lies inside the hull of the polygons for an absolute
$c_0>0$. That lemma requires only unit separation and
the existence of a unit neighbour at each centre.
For small $\delta_z$ there are six neighbours within
distance $2/\sqrt3$, with distances $l_i=1+O(\delta_z)$,
successive angles $\pi/3+O(\delta_z)$, and
\[
       \delta_z\ge\frac1{2\sqrt3}\sum_i(l_i-1)-O(\delta_z^2).
\]
In brief, the six directions come from comparing the areas
of the disjoint circular caps removed by neighbours with
the areas of caps of half-angle $\pi/6$. The linear term
comes from differentiating the cap area in the distance.

Call a centre good if $\delta_z\le40t$, and write $b$ for
the number of remaining centres. Use a centre as a sector
centre if every centre within distance two of it, including
itself, is good. At most $25b$ centres are omitted, by
packing disks of radius $1/2$. For the set $\mathcal E$ of
pairs of good centres at distance less than $2/\sqrt3$,
put
\[
       s_e=\sqrt3(l_e-1)/t,\qquad S=\sum_{e\in\mathcal E}s_e .
\]
These weights are nonnegative and uniformly bounded. Each
such distance contributes at both ends, so for the hull
area $H$ we get
\begin{equation}\label{area}
           H\ge Dn+tS/3+40tb-O(1+nt^2).
\end{equation}

At each sector centre take the six triangles formed with
successive neighbours. All their edges belong to $\mathcal E$,
since the outer lengths are $1+O(t)$ by the cosine law.
Group these triangles into sectors between consecutive tree
edges. At a leaf there is one full sector. In a sector of
$m$ triangles write $I$ for the sum of the weights on
its $m-1$ internal rays and $W$ for the sum on the $m$
outer edges. The angle is $2at$ for some integer $a$,
as both tree edges point along side normals. Set
$j=a-mh$. A triangle of radial weights $u,v$ and
opposite weight $w$ has angle
$\pi/3+(2w-u-v)t/3+O(t^2)$ at the centre by the cosine law.
The bounding tree edges have weight zero. Adding gives
\begin{equation}\label{sector}
             I-W=m/2-3j+O(t).
\end{equation}
At a vertex of tree degree $d$, the sums of $a,m$ are
$k,6$ respectively, so $\sum j=1$ and
\begin{equation}\label{dem}
          \sum_{\text{sectors here}}\tfrac34(1-j)=\tfrac34(d-1).
\end{equation}
We call $\tfrac34(1-j)$ the demand of the sector. Only
sectors with $j\le0$ have positive demand.

\section{Sharing an edge between two sectors}
Give each end of an edge $e\in\mathcal E$ the amount
$s_e/2$. Use the amount at a sector centre in the sector
having the edge as an internal ray. Tree edges have zero
weight. Amounts at omitted centres are initially unused.
The total is $S$.

A one-triangle sector has $I=0$ and hence $j\ge1$ by
\eqref{sector}. For $m\ge3$ and $j\le0$ the amount
available in the sector satisfies
\begin{equation}\label{spare}
 I/2\ge \tfrac34(1-j)+\tfrac14(m-3)-O(t).
\end{equation}
This follows by dropping $W\ge0$ in \eqref{sector}.
It allows a quarter to be given away on each internal
ray except the first and last.

For $m=2$ there is just one internal edge $ZX$. When
$j<0$ its half weight exceeds the demand for small $t$,
since $(1-3j)/2>3(1-j)/4$. For $j=0$ its weight is
at least $1-O(t)$, whereas its half must cover $3/4$.
When $j=0$ and $s_{ZX}<3/2$, transfer $1/4$ from the
end $X$ to the end $Z$.

\begin{lemma}\label{transfer}
After these transfers, each sector has at least its demand
up to $O(t)$, and any unused amounts remain nonnegative.
\end{lemma}
\begin{proof}
Take a transfer to $Z$ with bounding tree edges $ZB,ZC$.
The points $B,C$ are the two common near neighbours on
opposite sides of $ZX$. More precisely the triangles $ZBX$
and $ZCX$ have all sides $1+O(t)$, and at $X$ the rays
towards $B,C$ are the immediate neighbours of the ray
towards $Z$. This follows from the six directions at the
good centre $X$ and the near-equilateral angles.

Neither $XB$ nor $XC$ can be a tree edge. Indeed if $XB$
is a tree edge, $BZ$ and $BX$ are contacts making an angle
$\pi/3+O(t)$ at $B$. Since the angle is $2at$ for an
integer $a$, the single-triangle calculation gives
\[
                   s_{ZX}=3(a-h)-1/2+O(t).
\]
Nonnegativity forces $a-h\ge1$ and hence $s_{ZX}>3/2$
for small $t$, a contradiction. The same applies at $C$.
This calculation uses only the two contacts, even if
$B$ or $C$ is not a sector centre.

\begin{figure}
\centering
\begin{tikzpicture}[scale=2.4]
\coordinate (Z) at (0,0);
\coordinate (X) at (1,0);
\coordinate (B) at (.5,.866);
\coordinate (C) at (.5,-.866);
\draw[very thick,blue!65!black] (B)--(Z)--(C);
\draw[dashed] (B)--(X)--(C);
\draw[gray] (X)--(1.5,.866) (X)--(2,0) (X)--(1.5,-.866);
\draw[->,thick,red!70!black] (.93,0)--(.07,0);
\node[above] at (.5,0) {$1/4$};
\foreach \p/\where in {Z/left,X/right,B/above,C/below}{
 \fill (\p) circle (.018);
 \node[\where,fill=white,inner sep=1pt] at (\p) {$\p$};}
\end{tikzpicture}
\caption{A transfer from $X$ to $Z$. Neither dashed edge
can belong to the spanning tree. The ray towards $Z$ is
therefore separated from the bounding contacts at $X$ by
at least one other internal ray on each side.}
\end{figure}

It follows that at $X$ the edge cannot be the first or
last internal ray of any sector. In particular there is
no reverse request. When $X$ is a sector centre with
positive demand in this sector, \eqref{spare} pays for
all requests, since they use distinct rays among the
$m-3$ available. Otherwise the half weight on the edge
itself is at least $1/2-O(t)$ and can pay $1/4$ without
becoming negative. Every two-triangle sector requesting
a transfer now has at least $3/4-O(t)$. This proves the
assertion.
\end{proof}

There are at most $2n-2$ sectors. Summing the lemma and
\eqref{dem}, and using $\sum(d-1)=n-2$ over the whole
tree, gives
\[
                 S\ge \tfrac34(n-2-125b)-O(nt),
\]
since at most $25b$ omitted vertices have degree at most
six. The term $40tb$ in \eqref{area} absorbs the cost
$125tb/4$. This proves the lower bound in
Theorem~\ref{main}; the case $n=1$ follows by increasing
the constant.

\section{Choosing a stagger}
Write $c=\cos(t/2)$ and $s=\sin(t/2)$. Use type $A$
with outward normals $-t/2+2t\mathbb Z$ and type $B$
with the opposite normals. Along an almost horizontal row
the successive centres of types $A,B$ can be taken at
\[
                      (2ic,0),\qquad ((2i+1)c,-s).
\]
They share whole sides because $k$ is odd.

Suppose the next row is translated by
$((2r+1/2)c+\beta t,D+\alpha t)$ with $r$ an integer.
For like types the smallest squared distance between the
infinite rows is $1+(\beta+2D\alpha)t+O(t^2)$.
For unlike types it is
$1+(-\beta+2D(\alpha-1/2))t+O(t^2)$. Both first-order
coefficients must be nonnegative for a packing, forcing
$\alpha\ge1/4$. Equality requires $\beta=-D/2$. Thus a
half-step stagger without a correction would lose a factor
of two in the excess.

\begin{lemma}\label{rows}
Take $r=12$ and translation
\[
 V=((24+1/2)c-Dt/2+x,\ D+t/4+y),
\]
with
\[
 |x|\le400000t^2,\quad 600000t^2\le y\le1400000t^2.
\]
In a family of rows translated by successive multiples of
$V$, nonconsecutive centres in one row and all centres in
different rows are farther apart than $\sec t$ for small $t$.
\end{lemma}
\begin{proof}
The same-row separation is at least $2c$, and two rows
apart the vertical separation is at least $2D-s$. For
adjacent rows the two smallest squared distances, by type,
are
\[
 (c/2-Dt/2+x)^2+(D+t/4+y)^2,\qquad
 (c/2+Dt/2-x)^2+(D+t/4+y-s)^2 .
\]
Using $c/2\ge1/2-t^2/16$ and $s\le t/2$, expansion
and dropping the nonnegative squares of increments from
$1/2,D$ bound both below by
$1-|x|-t^2/16+2Dy>\sec^2 t$.
\end{proof}

\section{Realizing the translation}
The freedom of order $t^2$ in Lemma~\ref{rows} permits
a bounded number of whole-side steps to give the required
translation. We include the construction since rounding
the target displacement to first order would affect the
answer.

\begin{lemma}\label{link}
There is a walk of $34$ steps from type $A$ to type $A$
with displacement $V$ as in Lemma~\ref{rows}. The first
four steps are within $30^\circ$ of the downward vertical
and the last four within $30^\circ$ of the upward vertical.
The central $26$ steps approach two repetitions of a
downward oblique direction, $22$ horizontal steps to the
right and two repetitions of an upward oblique direction.
\end{lemma}
\begin{proof}
Let $p=(5/2,D)/4$, of length $\sqrt7/4$. Choose unit
vectors $u_-,u_+$ of mean $p$ with negative and positive
vertical components, respectively. Explicitly they are
$p\pm(3/\sqrt7)Jp$ where $J$ rotates by $\pi/2$.
The horizontal components are positive, the first greater
than $0.8$ and the second greater than $0.3$.
The first vertical component is less than $-0.4$ and
the second greater than $0.9$.
The limiting central steps in the statement, with these
oblique vectors, add to $(24.5,D)$. Round each to the
nearest grid direction available at its step. The resulting
sum $V_0$ changes by at most $26t$.

We use the paired rotations of \cite{F}. Put
\[
   W=\big((24.5c-Dt/2,D+t/4+10^6t^2)-V_0\big)/t .
\]
For small $t$ its norm is less than $30$. Write
$W=\lambda_1w_1+\lambda_2w_2$ with $w_1,w_2$ unit vectors
at angles $20^\circ$ to either side of the upward vertical.
Then $|\lambda_i|\le30/\sin40^\circ<50$. Let $R_\theta$
be rotation by $\theta$ and choose $|\eta_i|<5^\circ$
with $-800\sin\eta_i=\lambda_i$.
For each $i$ round the two directions
$R_{\eta_i}w_i,R_{-\eta_i}w_i$ to their available grids
as steps of the final group of four. Before modifying
these four steps use their negatives in reverse order for
the initial four steps. This respects the grids because
the parity reverses. Now rotate the first step of each
final pair by $400t$ and the second by $-400t$.
Both changes are allowed. The first variation for the
unrounded pair is
\[
   400tJ(R_{\eta_i}w_i-R_{-\eta_i}w_i)=t\lambda_i w_i.
\]
For each of the four changed steps rounding affects this
linear term by at most $400t^2$, and the Taylor remainder
is at most $(400t)^2/2$. Hence
$|V-V_0-tW|<400000t^2$, giving the required displacement.
\end{proof}

\section{A single path}
Take $M=\lceil\sqrt n\rceil$ and
$L=\max(5000,\lceil n/(2M)\rceil)$. Start the rows at
$P_j=jV$, $0\le j<M$. Relative to $P_j$ use centres
\[
                     (-2ic,0),\quad (-(2i+1)c,-s)
                      \qquad(0\le i\le L)
\]
of types $A,B$ respectively. For even $j$ with $j+1<M$
extend both right ends by identical forty-step links,
taking each direction nearest to the downward vertical.
The two link bottoms are of type $A$ and differ by $V$.
Connect them by the walk of Lemma~\ref{link}. For odd
$j$ join the corresponding left ends by a half-turn
of the same construction.

\begin{figure}
\centering
\begin{tikzpicture}[scale=.097]
\foreach \j in {0,1,2,3}{
 \begin{scope}[shift={({24.5*\j},{.8660254*\j})}]
  \draw[very thick,blue!70!black] (-41,0)--(0,0);
  \fill (0,0) circle (.5) (-41,0) circle (.5);
 \end{scope}
}
\foreach \j in {0,2}{
 \begin{scope}[shift={({24.5*\j},{.8660254*\j})}]
  \draw[thick] (0,0)--(0,-40) (24.5,.866)--(24.5,-39.134);
  \draw[thick,red!70!black] (0,-40)--(0,-44)--(1.74,-44.98)
    --(23.74,-44.98)--(24.5,-43.134)--(24.5,-39.134);
 \end{scope}
}
\draw[thick] (-16.5,.866)--(-16.5,40.866) (8,1.732)--(8,41.732);
\draw[thick,red!70!black] (-16.5,40.866)--(-16.5,44.866)
 --(-15.74,46.712)--(6.26,46.712)--(8,45.732)--(8,41.732);
\end{tikzpicture}
\caption{Alternating connections, shown schematically with
shortened rows. The central walks are shown in red.}
\end{figure}

Here are the clearance checks beyond Lemma~\ref{rows}.
All the following comparisons have fixed positive margins
above one in the limit. The limiting right links descend
vertically. Their noninitial points are at horizontal
distance at least $24.5$ from earlier rows and at vertical
distance at least $1+D$ from later rows. Within their
own row the closest nonconsecutive distance to the link
is $\sqrt2$. The four-step groups below the links stay
within two units of the vertical link lines, advancing
at least $D$ vertically per step in absolute value. They
therefore stay apart and have clearance from the rows.

The central walk has increasing horizontal coordinate in
the limit. On its first two steps and the horizontal run,
vertices other than the start lie at least $0.4$ below
the start, hence more than $D+0.4$ below any strictly
higher vertex of the initial group. The last two steps
are horizontally more than twenty units from that group.
The reverse comparison at the final group uses the vertical
component greater than $0.9$. Within the central walk any
two successive steps make an angle less than $90^\circ$
with each other, hence have resultant length greater than
$\sqrt2$. Every three successive steps advance horizontally
by more than $1.5$. These facts also show that points two
or more steps apart within a link and its adjacent four-step
group have the required clearance, by vertical advance.

Each right connection is within three horizontal units of
the interval between its row ends in horizontal projection.
Different right connections therefore have a gap of at
least $24.5-6$ in the limit. The parts below the links
are well to the right of earlier rows and well below
the remaining rows. These checks hold uniformly for small
$t$ because a connection has fixed length, the row
increments stay above $23$ horizontally and $0.8$ vertically,
and the four-step groups obey uniform angle bounds.

To justify the left connections put $U=(-(2L+1)c,-s)$.
The half-turn $z\mapsto(M-1)V+U-z$ preserves the family
of rows, reversing indices and exchanging types. Take
the images of the right connections for the corresponding
reversed pairs. The preceding checks use only the spacing
of at least two between starting indices. Each connection
lies within $74$ of its line of row ends, and these two
lines have distance
\[
       |\det(V,U)|/|V|\ge
       \big((2L+1)0.9\cdot0.8-26\big)/26>150.
\]
Thus connections on opposite sides cannot interfere.

All undesired separations exceed $\sec t$ for small $t$.
This gives a path, since $\sec t$ is twice the circumradius.
Every cell is within bounded distance of the parallelogram
generated by $(-2Lc,0)$ and $(M-1)V$. Its perimeter is
$O(\sqrt n)$ and its area is
\[
             2Lc(M-1)(D+t/4+y)
              \le n(D+t/4)+O(\sqrt n+nt^2).
\]
Enlarging by a disk of bounded radius costs $O(\sqrt n)$.
The rows alone contain at least $n$ cells. Truncation to
$n$ cells proves Theorem~\ref{main}.

\medskip
The accompanying file \texttt{Item21First.lean} checks the
angular arithmetic, sector inequalities, the numerical
exclusion at the opposite end, conservation and aggregation
of transfers, the area implication and stagger identities.
The geometric assignment and the construction are written
proofs.

\end{document}